\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\renewcommand{\needspace}[1]{\Needspace*{#1}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cO}{\mathcal{O}}

\begin{document}

\newcommand{\papertitle}{The constant field is Diophantine in every finitely generated field of characteristic zero}
\title[The constant field is Diophantine]{\papertitle}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{\href{mailto:manvirjaswal@icloud.com}{manvirjaswal@icloud.com}}
\urladdr{\url{https://manvirjaswal.github.io}}
\author{Jack Ryan}
\email{\href{mailto:therealjackryan14@gmail.com}{therealjackryan14@gmail.com}}
\date{December 17, 2026}
\hypersetup{pdftitle={\papertitle},pdfauthor={Manvir Jaswal and Jack Ryan},pdfkeywords={Hilbert's tenth problem, Diophantine sets, finitely generated fields, function fields, constant field, elliptic curves, Riemann-Hurwitz formula}}

\begin{abstract}
Let $L$ be a field finitely generated over $\Q$. We prove that the elements of $L$ algebraic over $\Q$ form a subset that is Diophantine in $L$ without parameters. In particular, $\Q$ is Diophantine in $\Q(t)$, which answers a question from the 2013 AIM problem list that earlier work answered assuming two conjectures, and one polynomial defines $\Q$ in $\Q(t_1,\dots,t_n)$ for every $n$. It follows that $\Z$ is Diophantine in every $L$; the abc inequality over number fields, proved in a recent preprint, enters only when the constant field is not totally real. With parameters, and with no use of that inequality, $\Z$ and every listable subset of a power of the constant field are Diophantine in every $L$ of positive transcendence degree. The proof uses the Riemann--Hurwitz formula to give each nonconstant element a discrete valuation at which a fixed polynomial in it has positive odd order. It also uses a predicate that excludes poles of odd order at every discrete valuation trivial on $\Q$, and an elliptic curve over $\Q$ whose points over $L$ are all defined over the constant field.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}

For a field $L$, a subset $A\subseteq L^r$ is \emph{Diophantine in $L$} if there is a polynomial $f$ in $\Z[X_1,\dots,X_r,Y_1,\dots,Y_s]$ such that
\[
A=\{x\in L^r:\ f(x,y)=0\text{ for some }y\in L^s\},
\]
and \emph{Diophantine in $L$ with parameters} if $f$ may have coefficients in $L$. Let $t$ be transcendental over $\Q$. R. M. Robinson proved that $\Q$ is first-order definable in $\Q(t)$ \cite{Robinson}, and Poonen found a single first-order formula that defines the constant field in every finitely generated field \cite[Theorem~1.3]{Poonen}. Whether an existential formula is enough was asked by Pheidas at the 2013 workshop of the American Institute of Mathematics on definability and decidability in number theory: ``Is $\Q$ existentially definable inside $\Q(t)$ (using the language of rings with $t$)?'' \cite[Question~4]{AIM}. Garcia-Fritz and Pasten proved that it is, assuming two conjectures on elliptic surfaces \cite[Theorem~1.3]{GFP}, and we know of no earlier unconditional proof. We prove it for the constant field of every finitely generated field of characteristic zero, without parameters.

\needspace{6\baselineskip}
\begin{theorem}\label{thm:main}
Let $L$ be a field finitely generated over $\Q$, and let $K$ be the set of elements of $L$ that are algebraic over $\Q$. Then $K$ is Diophantine in $L$: there is a polynomial $P_L\in\Z[X,Y_1,\dots,Y_s]$ such that an element $x$ of $L$ lies in $K$ if and only if $P_L(x,y)=0$ for some $y\in L^s$.
\end{theorem}

The set $K$ is a number field, the constant field of $L$. For fields of rational functions over $\Q$, one polynomial serves in any number of variables.

\begin{corollary}\label{cor:Qt}
There is a polynomial $P\in\Z[X,Y_1,\dots,Y_s]$ such that, for every $n\ge1$, an element $x$ of $\Q(t_1,\dots,t_n)$ lies in $\Q$ if and only if $P(x,y)=0$ for some $y\in\Q(t_1,\dots,t_n)^s$.
\end{corollary}

For $n=1$ this answers Pheidas's question; the definition does not use $t$. \Cref{cor:Qt} is a case of \cref{cor:uniform}, which covers every field between a number field $K$ of bounded degree and a field of rational functions over $K$, in any number of variables. By \cref{cor:genus}, one polynomial also defines $\Q$ in the function fields of all geometrically integral curves over $\Q$ of genus at most $g$, for each $g$.

Poonen's formula is the same for every finitely generated field but has universal quantifiers, and by his Proposition~6.4 \cite{Poonen} no existential formula defines the constant field in every finitely generated field of characteristic zero. So $P_L$ has to depend on $L$. Ours depends on it only through three choices: an integer $m\ge g+2$, where $g$ is the genus of a curve section of a fixed model of $L$ (a curve cut on it by general hyperplanes); an elliptic curve over $\Q$ of positive rank that has no points over $L$ other than its points over $K$; and a bound for $[K:\Q]$. For fields of rational functions, with the model $\mathbb P^n$, the genus is $0$ and every elliptic curve of positive rank qualifies, which is why one polynomial serves in \cref{cor:Qt}.

To define $K$ existentially, we need a test that accepts enough constants for their differences to give $\Q$ and rejects every element of $L$ that is not constant. Ours rests on two facts. The first is geometric. Let $G\in\Z[X]$ be a product of $2m$ distinct factors $X-j$ with $j\in\Z$, and let $\xi\in L\setminus K$. Cut a normal projective model of $L$, taken over an algebraic closure of $K$, by general hyperplanes to a smooth curve $H$ of genus $g$, on which $\xi$ restricts to a nonconstant function $f$ of some degree $d$. If each $\xi-j$ vanished to even order along every prime divisor, every zero of each $f-j$ on $H$ would have even order, so each of the $2m$ fibers $f^{-1}(j)$ would have at most $d/2$ points, and the Riemann--Hurwitz formula for $f\colon H\to\mathbb P^1$ rules this out once $m\ge g+2$. So for such $m$, $G(\xi)$ has positive odd order at some discrete valuation of $L$ that is trivial on $K$, and the bound on $m$ is sharp (\cref{rem:sharp}).

Over global function fields, Pasten and Vidaux force zeros of odd order of $G(x)$ by the Riemann--Hurwitz formula and turn them into poles of odd order, which a Pheidas predicate excludes; their Frobenius step, an existential definition of the powers $t^{q^s}$ of the variable, confines these zeros, outside a finite set of primes, to primes dividing $t^{q^s}-t$ \cite[Lemmas~3.1 and~3.2 and proof of Lemma~3.5]{PastenVidauxFF}. Over number fields they do the same with the abc conjecture in place of the Riemann--Hurwitz formula, and with an elliptic curve over $\Q$ whose rank does not grow in $K$ \cite[Theorem~1.1, Lemma~2.2 and \S\S3--7]{PastenVidaux}. Here rigidity of elliptic curves gives a curve whose points over $L$ all lie over $K$, and with the test described below it takes the place of their Frobenius step.

The second fact is arithmetic. Let $\Phi$ be the predicate of \cite[\S2.4]{JR}, which is OpenAI's predicate \cite[(3.2)]{OpenAI} in the form of \cite[\S5]{JaswalTR}; over $\Q$, predicates that exclude poles of odd order were first introduced by Pheidas \cite{Pheidas}, as Pasten and Vidaux note \cite[\S3]{PastenVidaux}. It asks for points with prescribed abscissae on two quadratic twists of the curve $y^2=x^3-x$. Over a number field it excludes poles of odd order at the primes not above $2$, $3$, $5$, $7$ or $17$ \cite[Lemma~2.10(a)]{JR}. The proof is a count of valuations, and it works at every discrete valuation $v$ of a field of characteristic zero with $v(3570)=0$, where $3570=2\cdot3\cdot5\cdot7\cdot17$ (\cref{sec:proof}). On the other hand, $\Phi$ holds at every rational number $b$ with $0<b<1$ and square reduced denominator whose numerator is divisible by $2^4$ and by the squares of $3$, $5$, $7$ and $17$ \cite[Lemma~2.10(b)]{JR}. This rests on a theorem that gives pairs of quadratic twists of $y^2=x^3-x$ of rank one with points whose abscissae lie in a prescribed square class \cite[Theorem~C.1]{JR}, proved there from work of Tian, Yuan and Zhang and of Smith.

The test feeds $\Phi$ an element in which a zero of odd order of $G(\xi)$ becomes a pole of odd order. Put $D=3570\,G(\xi)$ and, for $\eta\in L^\times$,
\begin{equation}\label{eq:c}
u=\frac{D}{D+\eta^2},\qquad c=\frac{2D}{(D+u^2)^2},
\end{equation}
whenever the denominators are nonzero, a shape due to Bhargava and Burungale \cite[\S5.2 and (5.5)]{BBQ}. Let $v$ be a discrete valuation trivial on $\Q$ with $v(D)=a$ positive and odd. If $v(\eta)=0$, then $v(c)=-a$, a pole of odd order; if $2v(\eta)>a$, then $v(c)=a$, a zero, which $\Phi$ does not exclude. The second case, with $v_p$ for an odd prime $p$ in place of $v$, lets rational $\xi$ pass, as $G(\xi)$ has positive odd order at only finitely many primes and a suitable rational point makes $\eta$ small at each of them. The first case has to hold at the valuation of odd order given by the first fact, which cannot be named in a formula. This is why $\Phi$ has to be sound, and $v(\eta)=0$ has to hold, at every discrete valuation trivial on $K$ at once. This condition on $\eta$ is what lets $\Phi$ see the valuation of odd order, and rigidity gives it.

There is an elliptic curve $E$ over $\Q$ with $E(\Q)$ infinite and $E(L)=E(K)$ \cite[Lemma~11.1(i)]{MB}, so for a point $P$ of $E(L)$ with $x(P)\ne0$ the element $\eta=1/x(P)$ is a nonzero constant. This is classical: a nonconstant point would be a nonconstant map to $E$ from a curve over a larger field, and such maps exist only for $E$ in finitely many isogeny classes over an algebraic closure. Denef used the case $L=K(t)$, for the curve $y^2=x^3-4$ \cite[Lemma~3.4]{Denef}, and Kim and Roush \cite[Proposition~3]{KimRoush} and Moret-Bailly \cite[Lemma~11.1(ii)]{MB} used the coordinates of such points to obtain Diophantine subsets of the constant field.

So the condition that $\Phi(c)$ holds for some point $P$ of $E(L)$ fails at every $\xi\in L\setminus K$. It holds at many rational $\xi$. When $\xi\in\Q$ is large and has negative valuation at every prime of a fixed finite set, let $P$ be a multiple of a point of infinite order in $E(\Q)$ that lies deep in the formal group at each prime $p$ at which $v_p(G(\xi))$ is positive and odd; then $c$ is one of the rational numbers at which $\Phi$ holds. The set of $\xi$ that pass is therefore contained in $K$ and contains all these rational numbers. The differences of its elements form a set $A$ with $\Q\subseteq A\subseteq K$, and $K$ is then the set of roots in $L$ of monic polynomials of a fixed degree $e\ge[K:\Q]$ with coefficients in $A$. Garcia-Fritz and Pasten's proof for $\Q(t)$ instead obtains, from the fibers of positive rank of an elliptic surface, a Diophantine set of rational numbers whose integers have positive lower density, and reaches $\Q$ by Schnirelmann's theorem \cite[Lemma~2.3 and Theorem~8.2]{GFP}; their conjectures give the density and keep the set inside $\Q$.

Without finite generation the statement of \cref{thm:main} fails, for example for $K((t))$. There the elements algebraic over $\Q$ form $K$ again, yet $K$ is not Diophantine, even with parameters: $K((t))$ is henselian, hence large (ample), and it is perfect, and Fehm proved that a perfect ample field has no existentially definable proper infinite subfield \cite{Fehm}. The predicate $\Phi$ is still sound at the $t$-adic valuation, and $G(j+t)$ has $t$-adic order $1$ for each root $j$ of $G$. What fails is $E(L)=E(K)$: the formal group of $E$ gives points of $E(K((t)))$ with $v_t(\eta)>0$, and for these $c$ has a zero at $t$, as in the second case above.

For function fields in one variable over a large field, algebraically closed fields among them, the constant field is known to be Diophantine: Koenigsmann proved that a field $k$ is Diophantine without parameters in every regular function field in one variable over $k$, when $k$ is large, or when $k^\times/k^{\times n}$ is finite for some $n>1$ prime to the characteristic of $k$ \cite{Koenigsmann}, \cite{FehmGeyer}. A number field satisfies neither condition. The sets of constants of Moret-Bailly above, and those of Eisenträger \cite[Theorem~5.4]{Eisentraeger}, have rational elements dense in given finite products of completions of $\Q$; density is what their proofs of undecidability use. Using Koenigsmann's theorem, Daans and Dittmann proved that if $k$ is a non-archimedean local field and $F$ is a regular function field in one variable over $k$, then every finitely generated $k$-subalgebra of $F$ with fraction field $F$ is \emph{universally definable} in $F$, that is, its complement in $F$ is Diophantine in $F$ with parameters \cite[Theorem~5.11]{DD}. With \cref{thm:main}, the same holds over number fields.

\begin{corollary}\label{cor:subalg}
Let $L$ be a field finitely generated over $\Q$ of transcendence degree $1$, with constant field $K$. Then every finitely generated $K$-subalgebra of $L$ with fraction field $L$ is universally definable in $L$.
\end{corollary}

\Cref{cor:subalg} follows from \cite[Proposition~5.10]{DD}, whose three hypotheses hold for $L$ over $K$: $K$ is Diophantine in $L$ by \cref{thm:main}; the valuation ring of every discrete valuation of $L$ trivial on $K$ is Diophantine in $L$ with parameters \cite[Theorem~10.11]{BDD}, \cite[Theorem~6.1]{MillerShlapentokh}; and every ring of $S$-integers of $L$ over $K$ is universally definable in $L$ \cite[Theorem~5.7]{DD}.

Hilbert's tenth problem over $L$, with coefficients in a suitable finitely generated ring, was known to have a negative answer when $L$ is transcendental over $\Q$, by Moret-Bailly \cite[Corollary~1.1.4]{MB} and, independently, Eisenträger \cite[Theorem~1.1]{Eisentraeger}. They extended Denef's method for $k(t)$ with $k$ formally real \cite[Theorem~B]{Denef} and the method of Kim and Roush for $k(t)$ with $k$ a subfield of a $p$-adic field, $p$ odd \cite[Corollary~22]{KimRoush}. Their proofs construct a Diophantine model of $\Z$ in $L$, with parameters, rather than a Diophantine definition of $\Z$ \cite[Remark~1.1.1]{MB}, \cite[\S1.1]{Eisentraeger}. With \cref{thm:main}, Diophantine definitions of $\Z$ in number fields give Diophantine definitions of $\Z$ in $L$.

\begin{corollary}\label{cor:Z}
Let $L$ be a field finitely generated over $\Q$, with constant field $K$. Then $\Z$ and the ring of integers $\cO_K$ of $K$ are Diophantine in $L$.
\end{corollary}

The proof combines \cref{thm:main} with a Diophantine definition of $\Z$ in $K$. For an arbitrary number field this is \cite[Theorem~A]{JR} and \cite[v2, Theorem~A]{BBTR}, which use the abc inequality over $K$ proved in a preprint of OpenAI \cite[Theorem~B]{OpenAIabc}; for a totally real field it is \cite[Theorem~C]{JR} and \cite[Theorem~A and Corollary~1.1(1)]{BBTR}, which use no form of that inequality. For $K=\Q$ it is the definition that the $\Z\Q$ Diophantine Project contributors developed from OpenAI's negative answer to Hilbert's tenth problem over $\Q$ \cite{OpenAI}, \cite{Glazer}; Bhargava and Burungale \cite[Theorem~A]{BBQ} and the first author \cite[Theorem~1.1]{JaswalQ} gave other proofs.

With parameters, that inequality can be avoided for every $L$ of positive transcendence degree. A subset of $K^r$ is \emph{listable} if the coordinates of its elements, in a fixed basis of $K$ over $\Q$, form a recursively enumerable set.

\needspace{4\baselineskip}
\begin{corollary}\label{thm:param}
Let $L$ be a field finitely generated over $\Q$ and transcendental over $\Q$, with constant field $K$. Then $\Z$, $\cO_K$ and every listable subset of $K^r$, for every $r\ge1$, are Diophantine in $L$ with parameters.
\end{corollary}

Denef showed, for a formally real field $k$, that a subset of $k$ that contains $\Z$ and is Diophantine in $k(t)$ gives a Diophantine definition of $\Z$ in $k(t)$, with $t$ as a parameter \cite[Proposition~2]{Denef}. For $L=\Q(t)$ Denef's proposition already applies, and it is how Garcia-Fritz and Pasten pass from $\Q$ to the listable subsets of $\Q$ \cite[proof of Theorem~8.3]{GFP}, so both conclusions of their Theorem~1.3 hold without their conjectures. Moret-Bailly remarked that in general a set $C_0$ with $\Z\subset C_0\subset K$ that is Diophantine in a semilocal ring of $L$ turns his model of $\Z$ in that ring into a definition there: an element is an integer if and only if it lies in $C_0$ and is congruent, modulo his parameter, to the first coordinate of a point of his elliptic curve \cite[Remark~10.3.2]{MB}. \Cref{thm:main} makes $K$ Diophantine in $L$ rather than in such a ring, so \cref{sec:integers} runs his argument in $L$, where the order of vanishing that the argument needs is read off from the isotropy of quadratic forms of Kim and Roush \cite[Proposition~7 and proof of Theorem~9]{KimRoush}, as in \cite[\S12]{MB}.

For a ring $R$, Diophantine subsets of $R$ with parameters are defined as for fields, with $f$ having coefficients in $R$. In transcendence degree $1$, Moret-Bailly and Shlapentokh proved that $\Z$ is Diophantine with parameters in every holomorphy ring \cite[Definition~3.1]{MS} of $L$ other than $L$, provided that some set of constants containing $\Z$ is Diophantine in $L$ with parameters \cite[Theorem~1.5]{MS}. \Cref{thm:main} provides such a set, $C_0=K$.

\needspace{4\baselineskip}
\begin{corollary}\label{cor:holo}
Let $L$ be a field finitely generated over $\Q$ of transcendence degree $1$, let $\mathcal P$ be the set of discrete valuations of $L$ trivial on its constant field, and let $W\subsetneq\mathcal P$ be infinite. Then $\Z$ is Diophantine with parameters in $\{x\in L: v(x)\ge0\text{ for all }v\in\mathcal P\setminus W\}$.
\end{corollary}

The corollary also holds for finite nonempty $W$, when the ring is a ring of $S$-integers, but there it was known, over any constant field of characteristic $0$ \cite{Shlapentokh92}, \cite[Theorem~3.8]{MillerShlapentokh}. Nor is transcendence degree $1$ needed. If $C\supseteq K$ is a subfield of $L$ over which $L$ has transcendence degree $1$, then \cite[Theorem~1.5]{MS}, which allows any constant field, with $C_0=K$ makes $\Z$ Diophantine with parameters in every holomorphy ring of $L$ over $C$ other than $L$. As $C$ varies, these rings include the valuation ring of each discrete valuation of $L$ trivial on $K$ whose residue field has transcendence degree $\operatorname{trdeg}L-1$ over $K$ (take for $C$ the field generated over $K$ by lifts of a transcendence basis of the residue field).

\Cref{thm:main} is due to the second author.

\section{Rigidity and a place of odd order}\label{sec:place}

\begin{lemma}[{\cite[Lemma~11.1(i)]{MB}}]\label{lem:rigid}
Let $k$ be a field of characteristic $0$ and $F$ a finitely generated regular extension of $k$. There is an elliptic curve $E$ over $\Q$ with $E(\Q)$ infinite and $E(F)=E(k)$.
\end{lemma}

Throughout, $L$ is a field finitely generated over $\Q$ and $K$ is its constant field. If $L$ is algebraic over $\Q$, then $L=K$ and \cref{thm:main} has nothing to prove, so we let $n\ge1$ be the transcendence degree of $L$ over $\Q$. As $K$ is algebraically closed in $L$ and has characteristic $0$, the extension $L/K$ is regular, so \cref{lem:rigid} applies to it, and $L$ is the function field of a geometrically integral variety over $K$. Normalizing the projective closure of an affine model, we fix a normal projective variety $V\subseteq\mathbb P^N_K$ with function field $L$. In characteristic $0$ the variety $V_{\bar K}=V\times_K\bar K$ is again normal, and its function field is the field $L\otimes_K\bar K$. A curve section of $V_{\bar K}$ is its intersection with $n-1$ hyperplanes of $\mathbb P^N_{\bar K}$. By Bertini's theorem a general curve section is a smooth irreducible curve; it lies in the smooth locus of $V_{\bar K}$, whose complement has codimension at least $2$, and general curve sections all have the same genus, which we denote by $g$. For $n=1$ the only curve section is $V_{\bar K}$ itself.

For a finite subset $J$ of a field we write $G_J=\prod_{j\in J}(X-j)$, and $G_m=G_{\{1,\dots,2m\}}$.

\begin{lemma}\label{lem:odd}
Let $X\subseteq\mathbb P^N_k$ be a normal projective variety over an algebraically closed field $k$ of characteristic $0$, let $g$ be the genus of a general curve section of $X$, and let $J\subset k$ be a set of $2m$ elements with $m\ge g+2$. For every $\xi\in k(X)\setminus k$ there are $j\in J$ and a prime divisor $\Delta$ of $X$ such that $v_\Delta(\xi-j)$ is positive and odd, and then $v_\Delta(G_J(\xi))=v_\Delta(\xi-j)$.
\end{lemma}

\begin{proof}
For $j\in J$ write $\operatorname{div}(\xi-j)=Z_j-Z_\infty$ with $Z_j$ and $Z_\infty$ effective and without common components. The divisor $Z_\infty$ of poles does not depend on $j$, and $Z_\infty\ne0$, since otherwise $\xi$ would be regular on the normal projective variety $X$, hence constant. Suppose that every coefficient of every $Z_j$ is even. Choose a general curve section $H$ of $X$. It is a smooth irreducible curve of genus $g$ in the smooth locus of $X$, it is not contained in the support of $Z_\infty$ or of any $Z_j$, and it is disjoint from the sets $\operatorname{Supp}Z_j\cap\operatorname{Supp}Z_\infty$, which have codimension at least $2$. It meets $\operatorname{Supp}Z_\infty$, as every curve section meets every divisor. Let $f$ be the restriction of $\xi$ to $H$.

At a point $x$ of $H$ in $\operatorname{Supp}Z_\infty$, $x$ lies in no $\operatorname{Supp}Z_j$, so $1/(\xi-j)$ is regular at $x$ and vanishes there; hence $f$ has a pole at $x$. At a point $x$ of $H$ outside $\operatorname{Supp}Z_\infty$, $\xi-j$ is regular at $x$, as $X$ is normal. The local ring of $X$ at $x$ is regular, hence factorial, so near $x$ we have $Z_j=2\operatorname{div}(h)$ for some $h$ in this ring, and $\xi-j=\epsilon h^2$ with $\epsilon$ a unit at $x$. Restricting to $H$, on which $h$ does not vanish identically, every zero of $f-j$ on $H$ has even order.

So $f$ is nonconstant, of some degree $d$, and $d\ge2$ if $g\ge1$, since a morphism of degree $1$ to $\mathbb P^1$ is an isomorphism. For $j\in J$ every point of $f^{-1}(j)$ has even ramification index, so $f^{-1}(j)$ has at most $d/2$ points and the ramification of $f$ above $j$ is at least $d-d/2=d/2$. The Riemann--Hurwitz formula for $f\colon H\to\mathbb P^1$ gives
\[
2g-2\ge-2d+2m\cdot\frac d2=d(m-2)\ge dg,
\]
which is false for $g=0$, and for $g\ge1$ since then $d\ge2$. Hence some $Z_j$ has an odd coefficient, at a prime divisor $\Delta$, and $v_\Delta(\xi-j)$ is positive and odd. For $j'\in J\setminus\{j\}$ the element $\xi-j'=(\xi-j)+(j-j')$ is a unit at $\Delta$, so $v_\Delta(G_J(\xi))=v_\Delta(\xi-j)$.
\end{proof}

\begin{remark}\label{rem:sharp}
The bound $m\ge g+2$ cannot be lowered to $m\ge g+1$. Let $J\subset k$ have $2g+2$ elements, and let $X$ be the smooth projective curve of genus $g$ with affine equation $y^2=G_J(x)$. For $\xi=x$ and $j\in J$, the only zero of $x-j$ is the point $(j,0)$, at which $x$ is ramified, so the zero has order $2$.
\end{remark}

\begin{proposition}\label{prop:place}
Let $m\ge g+2$. For every $\xi\in L\setminus K$ there is a discrete valuation $v$ of $L$, trivial on $K$, such that $v(G_m(\xi))$ is positive and odd.
\end{proposition}

\begin{proof}
As $K$ is algebraically closed in $L$, $\xi$ is transcendental over $K$, hence over $\bar K$, so it is a nonconstant function on $V_{\bar K}$. \Cref{lem:odd}, applied to $X=V_{\bar K}$ and $J=\{1,\dots,2m\}$, gives a prime divisor $\Delta$ of $V_{\bar K}$ at which $G_m(\xi)$ has positive odd order. The image of $\Delta$ in $V$ is a prime divisor $\Delta_0$, whose local ring is a discrete valuation ring of $L$ containing $K$, as $V$ is normal; let $v$ be its valuation and $\pi$ a uniformizer. Since $K$ is perfect, $\Delta_0\times_K\bar K$ is reduced, so $\pi$ generates the ideal of $\Delta$ at its generic point, and $v_\Delta$ restricts to $v$ on $L$. Hence $v(G_m(\xi))=v_\Delta(G_m(\xi))$.
\end{proof}

\section{Proof of \texorpdfstring{\cref{thm:main}}{Theorem 1.1}}\label{sec:proof}

For a field $k$ of characteristic $0$ and $b\in k$, the predicate $\Phi_k(b)$ of \cite[\S2.4]{JR} says that $b=0$, or that for some $\varepsilon$ in
\[
\mathcal E=\{\varepsilon_0,\,17\varepsilon_0:\ \varepsilon_0\in\{1,2,3,5,6,7,10,14\}\}
\]
there are $r,\omega\in k$ such that, with $b_\varepsilon=\varepsilon b$ and $H_b=b_\varepsilon(b_\varepsilon-b^2)$, the product $b_\varepsilon rH_b\omega$ is nonzero and
\[
b_\varepsilon(b_\varepsilon-r)(b_\varepsilon+r)\quad\text{and}\quad b_\varepsilon(b_\varepsilon\omega^2-rH_b)(b_\varepsilon\omega^2+rH_b)
\]
are squares in $k$. It is a finite disjunction of existential conditions with rational coefficients, so $\Phi_\Q(b)$ implies $\Phi_k(b)$.

\begin{lemma}\label{lem:sound}
Let $k$ be a field of characteristic $0$ and $v$ a discrete valuation of $k$ with $v(3570)=0$. If $b\in k$ satisfies $\Phi_k(b)$ and $v(b)<0$, then $v(b)$ is even.
\end{lemma}

\begin{proof}
The count is that of \cite[Lemma~2.10(a)]{JR}, made at an arbitrary discrete valuation. Suppose that $a=v(b)$ is negative and odd, and take $\varepsilon$, $r$, $\omega$ as in $\Phi_k(b)$. The primes dividing $\varepsilon$ divide $3570$, so $v(\varepsilon)=0$ and $v(b_\varepsilon)=a$. As $2a<a$, $v(b_\varepsilon-b^2)=2a$ and $v(H_b)=3a$, which is odd, so exactly one of $v(r)$ and $v(rH_b)$ is even. Put $(x,s)=(b_\varepsilon,r)$ if $v(r)$ is even and $(x,s)=(b_\varepsilon\omega^2,rH_b)$ otherwise. Then $v(x)$ is odd and $v(s)$ is even, so $v(x\pm s)=\min(v(x),v(s))$, and the element $b_\varepsilon(x-s)(x+s)$, which $\Phi_k(b)$ requires to be a square, has valuation $a+2\min(v(x),v(s))$. This is odd, and the element is nonzero, so it is not a square.
\end{proof}

Fix an integer $m\ge2$ and an elliptic curve $E$ over $\Q$ with $E(\Q)$ infinite, given by a Weierstrass equation with integer coefficients that is minimal at every prime \cite[Corollary~VIII.8.3]{Silverman}, and put $G=G_m$. For a field $F$ of characteristic $0$, we say that $\xi\in F$ \emph{passes the test in $F$} if $G(\xi)\ne0$ and there is a point $P\in E(F)$ with $x(P)\ne0$ such that, with $D=3570\,G(\xi)$, $\eta=1/x(P)$ and $u$, $c$ as in \eqref{eq:c}, the elements $D+\eta^2$ and $D+u^2$ are nonzero and $\Phi_F(c)$ holds. The valuations of $u$ and $c$ are computed below as Bhargava and Burungale compute them \cite[(5.7) and proof of Lemma~5.6]{BBQ}.

\begin{proposition}\label{prop:sound}
Suppose that $m\ge g+2$ and $E(L)=E(K)$. Then every element of $L$ that passes the test in $L$ lies in $K$.
\end{proposition}

\begin{proof}
Let $\xi\in L\setminus K$. If $G(\xi)=0$, then $\xi\in\{1,\dots,2m\}\subset K$; so $G(\xi)\ne0$, and \cref{prop:place} gives a discrete valuation $v$ of $L$, trivial on $K$, with $a=v(G(\xi))$ positive and odd. Suppose that $\xi$ passes the test with a point $P$. As $E(L)=E(K)$, $\eta=1/x(P)$ lies in $K^\times$ and $v(\eta)=0$. As $v(3570)=0$, $v(D)=a$, so $v(u)=a$, $v(D+u^2)=a$ and $v(c)=-a$. This contradicts \cref{lem:sound}, applied to $\Phi_L(c)$.
\end{proof}

\begin{proposition}\label{prop:complete}
Let $F$ be a field of characteristic $0$, and let $\xi\in\Q$ with $\xi>2m+1$ and $v_p(\xi)<0$ for each prime $p$ dividing $3570$. Then $\xi$ passes the test in $F$, with a point $P\in E(\Q)$.
\end{proposition}

\begin{proof}
Each factor $\xi-j$ of $G(\xi)$ exceeds $1$, so $D=3570\,G(\xi)>3570$. For a prime $p$ put $a_p=v_p(D)$, and let $S$ be the set of primes $p\nmid3570$ with $a_p$ positive and odd. For $n\ge1$ let $E_n(\Q_p)$ consist of the origin and the points $Q\in E(\Q_p)$ with $v_p(x(Q))\le-2n$. As the equation of $E$ is minimal at $p$, $E_1(\Q_p)$ is the image of the formal group of $E$ on $p\Z_p$, and $E_n(\Q_p)$ is the image of $p^n\Z_p$ \cite[Proposition~VII.2.2]{Silverman}. So $E_n(\Q_p)$ is a subgroup of $E_1(\Q_p)$ of finite index, since consecutive steps of the filtration of the formal group have quotient $\Z/p\Z$ \cite[Proposition~IV.3.2(a)]{Silverman}, and $E_1(\Q_p)$ has finite index in $E(\Q_p)$ \cite[Proposition~VII.2.1 and Corollary~VII.6.2]{Silverman}.

Fix a point $P_0\in E(\Q)$ of infinite order. For $p\in S$ let $n_p=\lfloor a_p/4\rfloor+1$, and let $N$ be a common multiple of the indices of the subgroups $E_{n_p}(\Q_p)$ in $E(\Q_p)$, $p\in S$. The points $[iN]P_0$, $i=1,2,3$, are distinct and different from the origin, and at most two points of $E$ have $x=0$; let $P$ be one of them with $x(P)\ne0$, and $\eta=1/x(P)\in\Q^\times$. We compute $v_p(c)$ for every prime $p$.

If $p\in S$, then $P\in E_{n_p}(\Q_p)$, so $v_p(\eta)\ge2n_p$ and $2v_p(\eta)>a_p$. Hence $v_p(D+\eta^2)=a_p$, $v_p(u)=0$, $v_p(D+u^2)=0$ and $v_p(c)=a_p>0$. If $p\nmid3570$ and $p\notin S$, then $a_p$ is even: either $v_p(\xi)<0$ and $a_p=2m\,v_p(\xi)$, or $v_p(\xi)\ge0$ and $a_p\ge0$ is not odd. So $v_p(c)=a_p-2v_p(D+u^2)$ is even. If $p\mid3570$, let $\delta=-v_p(\xi)\ge1$; each $\xi-j$ has valuation $-\delta$, so $a_p=1-2m\delta$, which is odd and negative. Then $v_p(D+\eta^2)=\min(a_p,2v_p(\eta))\le a_p$, so $v_p(u)\ge0$, $v_p(D+u^2)=a_p$ and
\[
v_p(c)=v_p(2)-a_p=v_p(2)+2m\delta-1.
\]
As $m\ge2$, this gives $v_2(c)\ge4$ and $v_p(c)\ge3$ for $p\in\{3,5,7,17\}$. So $c$ has square reduced denominator, and $0<c\le2D/D^2<1$ since $D>2$. By \cite[Lemma~2.10(b)]{JR}, $\Phi_\Q(c)$ holds, hence $\Phi_F(c)$. Finally $G(\xi)$, $D+\eta^2$ and $D+u^2$ are positive.
\end{proof}

To turn the test into one polynomial, fix $e\ge1$ and let $\ell$ be the least prime with $\ell>e$. If the elements of a field $F$ algebraic over $\Q$ form a field of degree at most $e$ over $\Q$, then $2$ is not an $\ell$-th power in $F$, since the roots of the irreducible polynomial $X^\ell-2$ have degree $\ell$. So for $h_1,h_2\in F$,
\begin{equation}\label{eq:merge}
h_1=h_2=0\quad\Longleftrightarrow\quad h_1^\ell-2h_2^\ell=0.
\end{equation}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:assemble}
There is a polynomial $P_{m,E,e}\in\Z[X,Y_1,\dots,Y_s]$, depending only on $m$, the equation of $E$ and $e$, with the following property. Let $F$ be a field of characteristic $0$ whose elements algebraic over $\Q$ form a field $K_F$ with $[K_F:\Q]\le e$. Then every $x\in K_F$ satisfies $P_{m,E,e}(x,y)=0$ for some $y\in F^s$. If moreover every element of $F$ that passes the test in $F$ lies in $K_F$, then every $x\in F$ with $P_{m,E,e}(x,y)=0$ for some $y\in F^s$ lies in $K_F$.
\end{proposition}

\begin{proof}
Let $A$ be the set of differences $\xi_1-\xi_2$ of elements of $F$ that pass the test in $F$. Then $\Q\subseteq A$. Indeed, for $\beta\in\Q$ choose $\xi_1\in\Q$ with $\xi_1>\max(2m+1,2m+1-\beta)$ and $v_p(\xi_1)<\min(0,v_p(\beta))$ for each $p\mid3570$; then $\xi_1$ and $\xi_1+\beta$ pass by \cref{prop:complete}, and $\beta$ is their difference. Let $M$ be the set of $x\in F$ with
\[
x^e+a_{e-1}x^{e-1}+\dots+a_0=0\quad\text{for some }a_0,\dots,a_{e-1}\in A.
\]
Each $x\in K_F$ lies in $M$, since its minimal polynomial $h$ over $\Q$ has some degree $d\le e$, and $x^{e-d}h(x)=0$ is monic of degree $e$ with coefficients in $\Q\subseteq A$. If every element that passes lies in $K_F$, then $A\subseteq K_F$, so every element of $M$ is algebraic over $K_F$ and lies in $K_F$.

It remains to define $M$ by one polynomial. With new variables for $\eta$, $u$, $c$ and the coordinates of $P$, and with $zw=1$ for each condition $z\ne0$ and $z=w^2$ for each square, the conditions become polynomial equations. A finite disjunction of systems, as in $\Phi_F(c)$, becomes the system of products of one equation from each. Clearing denominators and merging the equations by \eqref{eq:merge} gives $P_{m,E,e}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Take $m=g+2$, an elliptic curve $E$ given by \cref{lem:rigid} for $k=K$ and $F=L$, with a Weierstrass equation minimal at every prime, and $e=[K:\Q]$. By \cref{prop:sound}, every element that passes the test in $L$ lies in $K$, so by \cref{prop:assemble} the polynomial $P_L=P_{m,E,e}$ defines $K$ in $L$.
\end{proof}

\begin{corollary}\label{cor:uniform}
Let $e\ge1$, and let $E$ be an elliptic curve over $\Q$ with $E(\Q)$ infinite, given by a Weierstrass equation with integer coefficients minimal at every prime. Let $K$ be a number field with $[K:\Q]\le e$, and let $L$ be a field, not necessarily finitely generated, with $K\subseteq L\subseteq K(t_i:i\in I)$, where the $t_i$ are independent indeterminates. Then an element $x$ of $L$ lies in $K$ if and only if $P_{2,E,e}(x,y)=0$ for some $y\in L^s$.
\end{corollary}

\begin{proof}
The elements of $L$ algebraic over $\Q$ form $K$, as $K$ is algebraically closed in $K(t_i:i\in I)$, so by \cref{prop:assemble} every $x\in K$ satisfies $P_{2,E,e}(x,y)=0$ for some $y\in L^s$. Conversely, let $x\in L$ and $y\in L^s$ with $P_{2,E,e}(x,y)=0$. If $I$ is empty, then $L=K$. Otherwise $x$ and the coordinates of $y$ lie in $L_0=K(t_{i_1},\dots,t_{i_N})$ for finitely many indices, and we may assume $N\ge1$. We take $\mathbb P^N_K$ as the model of $L_0$; its curve sections are lines, so $g=0$ and $m=2\ge g+2$. Moreover $E(L_0)=E(K)$. By induction on $N$ it suffices that $E(F(t))=E(F)$ for every field $F$ of characteristic $0$, and a point of $E(F(t))$ outside $E(F)$ would be a nonconstant morphism from $\mathbb P^1_F$ to $E$, which the Riemann--Hurwitz formula excludes. So \cref{prop:sound} applies to $L_0$, and \cref{prop:assemble} for $F=L_0$ gives $x\in K$.
\end{proof}

\Cref{cor:Qt} is the case $K=\Q$, $e=1$ and $L=\Q(t_1,\dots,t_n)$.

\begin{corollary}\label{cor:genus}
For $g\ge0$, one polynomial defines $\Q$ in every field $L$ finitely generated over $\Q$ with constant field $\Q$ and a normal projective model whose general curve sections have genus at most $g$, in particular in the function field of every geometrically integral curve over $\Q$ of genus at most $g$.
\end{corollary}

For $g\ge1$ our argument cannot use one elliptic curve $E$ for all of them, since for the function field $L$ of $E$ itself the generic point lies in $E(L)\setminus E(\Q)$.

\begin{proof}
Choose distinct primes $p_1,\dots,p_{g+1}$ and elliptic curves $E_i$ over $\Q$ with $E_i(\Q)$ infinite and $j(E_i)=1/p_i$, given by Weierstrass equations minimal at every prime \cite[Corollary~VIII.8.3]{Silverman}; a quadratic twist of positive rank \cite[Lemma~8.3.1]{MB} of any curve with $j$-invariant $1/p_i$ will do. For $i\ne k$, $E_i$ and $E_k$ are not isogenous over $\bar\Q$: as $j(E_k)$ is integral at $p_i$ and $j(E_i)$ is not, only $E_k$ has potentially good reduction at $p_i$, which by the criterion of Néron, Ogg and Shafarevich passes along isogenies \cite[Proposition~VII.5.5 and Corollary~VII.7.2]{Silverman}.

Merging the conditions $P_{g+2,E_i,1}(x,y^{(i)})=0$ of \cref{prop:assemble}, $i\le g+1$, with disjoint $y^{(i)}$ by \eqref{eq:merge} for $e=1$ gives a polynomial $P_g$. Let $L$ be as in the statement; $\Q$ is algebraically closed in $L$, so \eqref{eq:merge} holds in $L$, and by \cref{prop:assemble} each $x\in\Q$ satisfies $P_g(x,y)=0$ for some $y$. Conversely, let $x\in L$ with $P_g(x,y)=0$ for some $y$, and $L\ne\Q$. With $V$ in \cref{sec:place} such a model of $L$, $m=g+2$ satisfies the bound of \cref{prop:sound}, so \cref{prop:sound,prop:assemble} give $x\in\Q$ once $E_i(L)=E_i(\Q)$ for some $i$. Suppose instead that each $E_i$ has a point $Q_i\in E_i(L)\setminus E_i(\Q)$, a rational map from $V_{\bar\Q}$ to $E_i$ with a coordinate in $L\setminus\Q$, transcendental over $\Q$. A general curve section $H$ of $V_{\bar\Q}$ is smooth, of genus at most $g$, and meets the domains of the $Q_i$, and as in the proof of \cref{lem:odd} these coordinates are nonconstant on $H$, each having a pole where $H$ meets its divisor of poles. As $H$ is a smooth curve, $Q_i$ restricts to a nonconstant morphism $H\to E_i$, and $E_i$ is isogenous over $\bar\Q$ to a factor of the Jacobian of $H$ \cite[proof of Lemma~11.1(i)]{MB}. By Poincaré's reducibility theorem the Jacobian, of dimension at most $g$, has at most $g$ isogeny classes of elliptic factors, a contradiction.
\end{proof}

\section{The integers}\label{sec:integers}

We use \cref{sec:place,sec:proof} only through \cref{thm:main} and \eqref{eq:merge}, which merges equations over $L$ with $e=[K:\Q]$. In each case it suffices to treat $\Z$: as $K$ is algebraically closed in $L$, $\cO_K$ is the set of roots in $L$ of monic polynomials in $\Z[X]$ of degree $[K:\Q]$.

\begin{proof}[Proof of \cref{cor:Z}]
By \cite[Theorem~A]{JR}, or by \cite[Theorem~C]{JR} when $K$ is totally real, there is a polynomial $h\in\Z[X,Y_1,\dots,Y_r]$ such that an element $x$ of $K$ is an integer if and only if $h(x,y)=0$ for some $y\in K^r$. Then $x\in L$ is an integer if and only if there are $y_1,\dots,y_r\in L$ such that $x,y_1,\dots,y_r$ lie in $K$ and $h(x,y)=0$, and by \cref{thm:main} this is Diophantine in $L$.
\end{proof}

\begin{lemma}\label{lem:isotropy}
Let $\kappa$ be a number field containing elements $i$, $a$, $\varpi$ with $i^2=-1$ and $a$ a root of unity, such that $\langle1,a\rangle\langle1,\varpi\rangle$ is anisotropic over $\kappa$ and isotropic at the places of $\kappa$ above $2$. Let $f$ be transcendental over $\kappa$, let $\operatorname{ord}_0$ and $\operatorname{ord}_\infty$ be the valuations of $\kappa(f)$ with $\operatorname{ord}_0(f)=1$ and $\operatorname{ord}_\infty(f)=-1$, and for $r$, $c_3$, $c_5$ in an extension of $\kappa(f)$ put
\begin{gather*}
u_0=(1+f)^3r+c_3f^3+c_5f^5,\\
\phi_0=\langle f,af,-1,-u_0\rangle\langle1,\varpi\rangle,\qquad\phi_1=\langle f,af,-1,-au_0\rangle\langle1,\varpi\rangle.
\end{gather*}
Then for every $r\in\kappa(f)$ with $\operatorname{ord}_\infty r=-2$ and $\operatorname{ord}_0r=1$ there are $c_3,c_5\in\kappa$ making $\phi_0$ and $\phi_1$ isotropic over $\kappa(f)$.
\end{lemma}

For $r\in\Q(f)$ this is stated in \cite[\S12.5.2]{MB}, by way of \cite[Proposition~19]{KimRoush}, whose condition~(1) cannot hold when $g_2=u_0/f$ of \cite[(3.4)]{KimRoush} has degree at least $2$, as for $r=f+f^2$; so we argue directly.

\begin{proof}
Put $\psi=\langle1,a\rangle\langle1,\varpi\rangle$. We make $\phi_0$ and $\phi_1$ isotropic by making $\psi$ represent two polynomials, using the Hasse--Minkowski theorem and a count of parities. We choose $c_5$ and $\lambda,\mu\in\kappa[f]$ so that, at each of the finitely many places $w$ of $\kappa$ at which $\psi$ is anisotropic, the two polynomials, without their terms in $c_3$, take values whose valuations all have one parity at the points of extensions of $\kappa_w$ of odd degree near $0$, near $\infty$ and near the finite poles of $r$. Their terms in $c_3$ are products of $c_3$, a root of unity and a square, and we choose $c_3$ with valuation of the other parity at each such $w$, and with absolute value at $w$ large enough for these terms to dominate at the remaining points, so that neither polynomial has a root in an extension of $\kappa_w$ of odd degree.

As $\psi$ is the reduced norm form of the quaternion algebra $(-a,-\varpi)$, its nonzero values over any field containing $\kappa$ form a group. Let $\Sigma$ be the set of places $w$ of $\kappa$ with $\psi$ anisotropic over the completion $\kappa_w$, and $v_w$ the normalized valuation of $\kappa_w$ for finite $w$. Let $w$ be finite and not above $2$, and $M$ a finite extension of $\kappa_w$. If $\varpi$ has even valuation in $M$, rescaling two variables turns $\psi$ into a form with unit coefficients, as $a$ is a root of unity, whose reduction has a nontrivial zero by the Chevalley--Warning theorem, which lifts by Hensel's lemma; if $M$ has even residue degree over $\kappa_w$, the unit $-a$ is a square in $M$. In both cases $\psi$ is isotropic over $M$. As $\kappa$ has no real place, since $i\in\kappa$, and $\psi$ is isotropic above $2$, $\Sigma$ is a finite set of finite places not above $2$, $v_w(\varpi)$ is odd for $w\in\Sigma$, and for $w\in\Sigma$, $\psi$ is isotropic over every extension of $\kappa_w$ of even degree, as its ramification index or residue degree is even. Moreover $\psi$ represents every $c\in\kappa^\times$, as $\psi\perp\langle-c\rangle$, of dimension $5$, is isotropic over every completion of $\kappa$, hence over $\kappa$ by the Hasse--Minkowski theorem, and $\psi$ is anisotropic.

Let $P\in\kappa[f]$ be monic irreducible with $\psi$ isotropic over $\kappa_P=\kappa[f]/(P)$; we show by induction on $d=\deg P$ that $P$ is a value of $\psi$. Lift a nonzero isotropic vector over $\kappa_P$ to $Z\in\kappa[f]^4$ with entries of degree less than $d$ and, dividing by their greatest common divisor, which is prime to $P$, without common factor. Then $\psi(Z)=PR$ with $\deg R\le d-2$, and $R\ne0$, as $Z$ takes a nonzero value at some element of $\kappa$ and $\psi$ is anisotropic over $\kappa$. Each monic irreducible factor $P'$ of $R$ divides $\psi(Z)$, while $Z$ is nonzero modulo $P'$, so $\psi$ is isotropic over $\kappa_{P'}$, $P'$ is a value of $\psi$ by induction, and so are $R$ and $P=\psi(Z)/R$. Now let $h\in\kappa[f]$ have no root in an extension of $\kappa_w$ of odd degree, for each $w\in\Sigma$. For a monic irreducible factor $P$ of $h$ over $\kappa$, the completions of $\kappa_P$ above $w\in\Sigma$ are generated over $\kappa_w$ by roots of $h$, so they have even degree over $\kappa_w$. So $\psi$ is isotropic over every completion of $\kappa_P$, hence over $\kappa_P$ by the Hasse--Minkowski theorem, and $P$, and hence $h$, is a value of $\psi$.

Write $r=fA/B$ with coprime $A,B\in\kappa[f]$ and $B$ monic of degree $b$; then $A(0)B(0)\ne0$ and $\deg A=b+1$. Choose $c_5\in\kappa$ so that $U=(1+f)^3AB+c_5f^4B^2$, of degree at most $2b+4$, has coefficient $U(0)=A(0)B(0)$ in degree $2b+4$. Then $B$ divides $U$, and $u_0=f(U+c_3f^2B^2)/B^2$. For $\varepsilon\in\{1,a\}$ and $\lambda,\mu\in\kappa[f]$ put $\rho_\varepsilon=\varepsilon U+f(\lambda^2+\varpi\mu^2)$ and $h_\varepsilon=\rho_\varepsilon+\varepsilon c_3f^2B^2$. The form $\phi_0$, respectively $\phi_1$, is $f\psi\perp-\langle1,\varpi\rangle\perp-\varepsilon u_0\langle1,\varpi\rangle$ with $\varepsilon=1$, respectively $\varepsilon=a$. If $h_\varepsilon=\psi(Z)$ with $Z\in\kappa(f)^4$, then $f\psi(Z/B)=fh_\varepsilon/B^2=\varepsilon u_0+(f\lambda/B)^2+\varpi(f\mu/B)^2$, so $(Z/B,f\lambda/B,f\mu/B,1,0)$ is an isotropic vector of that form. So it suffices to choose $\lambda$, $\mu$ and $c_3$ so that, for every $w\in\Sigma$, neither $h_1$ nor $h_a$ has a root in an extension of $\kappa_w$ of odd degree.

For $w\in\Sigma$ fix an algebraic closure of $\kappa_w$ with the extended absolute value $|\cdot|$, and let $v_M$ be the normalized valuation of a finite extension $M$ of $\kappa_w$ in it. If $[M:\kappa_w]$ is odd, so is the ramification index, and $v_M(c)\equiv v_w(c)\pmod2$ for $c\in\kappa_w^\times$. For a root $\beta$ of $B$ of odd degree over $\kappa_w$, $\varpi$ has odd valuation in $\kappa_w(\beta)$ and $\beta\ne0$, so exactly one of $\beta$ and $\varpi\beta$ has valuation in $\kappa_w(\beta)$ of the parity of $v_w(U(0))$, the same for all conjugates of $\beta$. By the Chinese remainder theorem modulo the irreducible factors of $B$ over $\kappa_w$ of odd degree, and weak approximation in $\kappa$, there are $\lambda,\mu\in\kappa[f]$ of degree less than $b$ such that, for all $w\in\Sigma$ and all such $\beta$, $(\lambda(\beta),\mu(\beta))$ is so close to $(1,0)$ in the first case and to $(0,1)$ in the second that $\rho_\varepsilon(\beta)=\beta(\lambda(\beta)^2+\varpi\mu(\beta)^2)$ has the valuation of $\beta$, respectively $\varpi\beta$, of the parity of $v_w(U(0))$. Also $\rho_\varepsilon$ has degree $2b+4$ and leading coefficient and constant term $\varepsilon U(0)$.

For each $w\in\Sigma$ choose $\delta\in(0,1)$ such that, for both $\varepsilon$, distinct roots of $B$ are at distance more than $\delta$, and $|\rho_\varepsilon(\theta)|$ equals $|U(0)|$ for $|\theta|\le\delta$, $|U(0)\theta^{2b+4}|$ for $|\theta|\ge1/\delta$, and $|\rho_\varepsilon(\beta)|$ for $|\theta-\beta|<\delta$ with $\beta$ a root of $B$ of odd degree over $\kappa_w$. By weak approximation there is $c_3\in\kappa$ such that, for every $w\in\Sigma$ and $\delta$ chosen for $w$, $v_w(c_3)\not\equiv v_w(U(0))\pmod2$ and $|c_3|\delta^{2b+2}>|\rho_\varepsilon(\theta)|$ for $|\theta|\le1/\delta$ and both $\varepsilon$. Let $\theta$, in an extension $M$ of $\kappa_w$ of odd degree, satisfy $h_\varepsilon(\theta)=0$, so that $\rho_\varepsilon(\theta)=-\varepsilon c_3\theta^2B(\theta)^2$, which, if nonzero, has valuation in $M$ of the parity of $v_w(c_3)$. If $|\theta|\le\delta$ or $|\theta|\ge1/\delta$, then $\rho_\varepsilon(\theta)$ is nonzero with valuation of the parity of $v_w(U(0))$, as $2b+4$ is even, a contradiction. If $|\theta-\beta|<\delta$ for a root $\beta$ of $B$, then $\kappa_w(\beta)\subseteq M$ by Krasner's lemma, as the conjugates of $\beta$ are roots of $B$; so $\beta$ has odd degree over $\kappa_w$, $[M:\kappa_w(\beta)]$ is odd, and $v_M(\rho_\varepsilon(\theta))=v_M(\rho_\varepsilon(\beta))$ again has the parity of $v_w(U(0))$. Otherwise $\delta<|\theta|<1/\delta$ and $|B(\theta)|\ge\delta^b$, as $B$ is monic, so $|\varepsilon c_3\theta^2B(\theta)^2|>|\rho_\varepsilon(\theta)|$, which is impossible too.
\end{proof}

\begin{proof}[Proof of \cref{thm:param}]
The corollary is \cref{thm:main} fed into Moret-Bailly's proof that $L$ is positive-existentially undecidable when $K$ lies in a $p$-adic field with $p$ odd \cite[\S12]{MB}. There his model of $\Z$ becomes a definition, as in \cite[Remark~10.3.2]{MB}, with the isotropy of quadratic forms in place of the congruence modulo $f$; we keep his notation.

Fix an odd prime $p$ and an embedding of $K$ into a finite extension of $\Q_p$. We follow the set-up of \cite[\S\S12.2--12.5]{MB}, with $C=\kappa$ in \S12.5. Thus $\kappa$ is a finite extension of $K$, inside a finite extension of $\Q_p$, with properties (i)--(iii) of \cite[\S12.2]{MB} for $L'=L\otimes_K\kappa$, which is a field as $L/K$ is regular. By (ii), which Moret-Bailly takes from \cite[Proposition~8]{KimRoush}, $\kappa$ contains elements $i$, $a$, $\varpi$ satisfying the hypotheses of \cref{lem:isotropy}, with $\varpi$ of odd $p$-adic valuation. The element $f\in L'$ of (iii) is transcendental over $\kappa$, and by (i) and (iii) every anisotropic quadratic form over $\kappa(f)$ remains anisotropic over $L'$ \cite[Lemma~12.2.1]{MB}. Weil restriction from $L'$ to $L$ takes sets Diophantine in $L'$ with parameters to sets Diophantine in $L$ with parameters \cite[\S12.2]{MB}.

The set $\Lambda\subset L'^2$, Diophantine in $L'$ with parameters, consists of the multiples $n\gamma$, $n\in\Z$, of a point $\gamma$ of a curve over $\Q(f)$ that Moret-Bailly builds from an elliptic curve over $\Q$ \cite[\S12.3 and Proposition~10.2]{MB}. The first coordinate $u(n\gamma)$ is congruent to $n$ modulo $f$: it lies in $\Q(f)$ and $\operatorname{ord}_0(u(n\gamma)-n)\ge1$ \cite[(84), (91) and \S9.3]{MB}. Moreover $\operatorname{ord}_\infty u(n\gamma)\ge-1$ \cite[Proposition~9.5.1(ii)]{MB}. The field $\kappa$ is Diophantine in $L'$ by \cref{thm:main}, since $L'$ is finitely generated over $\Q$ with constant field $\kappa$, and its rational elements, $\Q$, are dense in $\Q_p$. Let $\mathcal D$ be the set of $r\in L'$ for which some $c_3,c_5\in\kappa$ make $\phi_0$ and $\phi_1$ of \cref{lem:isotropy} isotropic over $L'$. It is Diophantine in $L'$ with parameters and, by \cref{lem:isotropy}, contains every $r\in\Q(f)$ with $\operatorname{ord}_\infty r=-2$ and $\operatorname{ord}_0r=1$. Put, as in the proof of \cite[Lemma~12.4]{MB},
\[
s(r)=f+f^2+\Bigl(\frac r{1+f^2}\Bigr)^2.
\]
We claim that an element $\alpha$ of $L$ is an integer if and only if $\alpha\in K$ and $s(\alpha-u(z))\in\mathcal D$ for some $z\in\Lambda$.

If $\alpha=n\in\Z$, take $z=n\gamma$ and $r=n-u(z)\in\Q(f)$. Then $\operatorname{ord}_0r\ge1$ and $\operatorname{ord}_\infty r\ge-1$, so $r/(1+f^2)$ has positive order at $0$ and at $\infty$, and $s(r)$ has $\operatorname{ord}_0s(r)=1$ and $\operatorname{ord}_\infty s(r)=-2$. So $s(r)\in\mathcal D$. Conversely, let $\alpha\in K$ and $z=n\gamma$ with $s(r)\in\mathcal D$ for $r=\alpha-u(z)$, and suppose that $\alpha\ne n$. Unlike in \cite[\S12.5.1]{MB}, where $r$ lies in $\Q(f)$, here $r=(\alpha-n)-(u(z)-n)$ lies in $\kappa(f)$, with $\alpha-n\in\kappa^\times$; this is the one step beyond his argument. So $\operatorname{ord}_0r=0$, and $\operatorname{ord}_0s(r)=0$. For all $c_3,c_5\in\kappa$, the element $u_0$ built from $s(r)$ lies in $\kappa(f)$ and has order $0$ at $0$, which is even. As $-1=i^2$ is a square in $\kappa$, the forms $\phi_0$ and $\phi_1$ are isometric to the two forms of \cite[Proposition~7]{KimRoush} for the constants $a$ and $b=\varpi$ and the function $u_0$, and $\langle1,-a\rangle\langle1,\varpi\rangle$ is isometric to $\langle1,a\rangle\langle1,\varpi\rangle$, which is anisotropic over $\kappa$. By that proposition one of $\phi_0$, $\phi_1$ is anisotropic over $\kappa(f)$, hence over $L'$. So $s(r)\notin\mathcal D$, a contradiction.

By \cref{thm:main} and the passage from $L'$ to $L$, the claim makes $\Z$, and with it $\cO_K$, Diophantine in $L$ with parameters. For a listable $S\subseteq K^r$, the numerators and denominators of the coordinates of its elements in a fixed basis $\omega_1,\dots,\omega_d$ of $K$ over $\Q$ form a recursively enumerable set, which is Diophantine over $\Z$ by the theorem of Davis, Putnam, Robinson and Matiyasevich \cite{DPR}, \cite{Matiyasevich}. So $S$ is Diophantine in $L$ with parameters, the $\omega_\nu$ among them. In transcendence degree $1$, $\Z$ is also Diophantine in $L$ with parameters by \cref{cor:holo}, as the valuation ring of each $v\in\mathcal P$ is Diophantine in $L$ with parameters \cite[Theorem~6.1]{MillerShlapentokh}.
\end{proof}

\begin{remark}\label{rem:param}
The formula of the claim above does not remain a definition of $\Z$ when $f$ is quantified. If $f=z^2$ for some $z\in L'\setminus\kappa$, then $\langle f,-1\rangle$, a subform of $\phi_0$ and of $\phi_1$, is isotropic, so $\mathcal D=L'$. The origin $(0,0)$ satisfies Moret-Bailly's equations for $\Lambda$ whatever $f$ is \cite[Remark~10.3.1]{MB}, and has $u=0$. So, with $f$ quantified, every $\alpha\in K$ would pass.
\end{remark}

\section{What is not known}\label{sec:open}

\Cref{cor:Z} defines $\Z$ in $L$ without parameters by way of a Diophantine definition of $\Z$ in $K$, and when $K$ is not totally real the one we use rests on the abc inequality over $K$. Whether $\Z$, or $\cO_K$, is Diophantine in $L$ without parameters and without that inequality, for such $K$, we do not know. \Cref{thm:param} gives it with parameters.

We do not know whether $K$ is universally definable in $L$ when $L$ has transcendence degree at least $2$; in transcendence degree $1$ it is \cite[Theorem~5.7 and Remark~5.13]{DD}.

\addtocontents{toc}{\protect\setcounter{tocdepth}{0}}
\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
The AI models Claude Fable~5.2 (Anthropic) and GPT-6.3 Astra (OpenAI) were used throughout the research, checking and writing of this work. The authors take full responsibility for its content.

\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\bibliographystyle{amsalpha}
\bibliography{refs}

\end{document}